\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Separating recurrence and convergence for powers and commuting transformations},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={multiple recurrence, multiple norm convergence, commuting transformations, sparse sequences, finite labels}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Recurrence and convergence for powers]{Separating recurrence and convergence for powers and commuting transformations}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\E}{\mathbb E}
\newcommand{\Fp}{\mathbb F_p}
\begin{document}
\begin{abstract}
We construct two strictly increasing positive integer sequences with arbitrarily prescribed successive gaps: the first gives quantitative multiple recurrence for all finite integer-power patterns of every single invertible probability-preserving transformation, yet forbids even two-dimensional corner recurrence in one jointly ergodic commuting system with an event of measure arbitrarily close to \(1/12\). Along the second, all finite multiple averages of powers of every single transformation converge in \(L^2\), but a single-event corner correlation in a jointly ergodic commuting pair has divergent Cesàro averages; in particular the corresponding commuting averages fail weak convergence. Both constructions use a common ordered cancellation and finite-label mechanism, extended in the convergence case by parameterized convolution averages and a universal equal-weight extraction.
\end{abstract}
\maketitle

\section{Introduction}
A transformation \(T\) of a probability space is always assumed invertible and measure preserving, and we use the notation \(T^nf=f\circ T^n\). For commuting transformations \(T_1,\ldots,T_k\) the action of \(\Z^k\) is defined by their commuting product. Questions about a single sequence of times distinguish the powers of one transformation from independently chosen commuting generators. Bergelson~\cite[Definition 5.2 and Question 8, p.~52]{Berg} asks whether a set of two-recurrence for a single transformation must recur for two commuting transformations, and asks the analogous higher-order questions. Frantzikinakis~\cite[Section 4.5, Problems 6--7]{Problems} asks both whether two-convergence for powers implies two-convergence for commuting transformations, and whether their two-recurrence notions can be separated. The recurrence property for powers in \cite[Definitions 3.1--3.2]{Problems} includes all choices of nonzero integer coefficients in the finite pattern, and the convergence property in Definitions 3.3--3.4 allows arbitrary integer coefficients and bounded input functions, with convergence in the mean. It is important that a recurrence assertion only gives existence of individual good times; failure of recurrence does not by itself prove divergence of averages.

We answer Problem 7 affirmatively and the proposed implication in Problem 6 negatively, with all finite orders on the single-transformation side and an arbitrarily sparse increasing sequence in each case. The sequences are separately constructed, not one sequence with both features. The second sequence in fact lies in one nonzero residue class modulo three and hence does not have even ordinary recurrence for every transformation.

For the scalar correlation version of the convergence question there is a closely related established result of Frantzikinakis~\cite[Theorem 1.5]{Nil}: for strictly increasing \(r_n=O(n)\), convergence along \(r_n\) against every \((\ell-1)\)-step nilsequence, convergence of the scalar correlations of the particular powers \(k_i r_n\) with \(k_i=\ell!/i\), and convergence of scalar correlations for \(\ell\) commuting transformations are equivalent. Conjecture 1 there proposes that the growth assumption in Theorems 1.5--1.6 can be removed. The second construction below contradicts the proposed unrestricted scalar implication of Theorem 1.5 at order \(\ell=3\): use \(T_1=S_1,T_2=S_2,T_3=\mathrm{id}\), with the three inputs \(1_E\), so the three-transformation correlation is precisely \(\nu(E\cap S_1^{-a_j}E\cap S_2^{-a_j}E)\), whose Ces\`aro mean diverges. Our single-transformation norm convergence covers all finite powers, in particular \(k_i=3!/i=6,3,2\), and hence their scalar correlations. We use no contradiction to the theorem in its linearly bounded range. Examples separating different orders of power recurrence appear in Frantzikinakis--Lesigne--Wierdl~\cite{FLW}; the distinction here is between powers and different commuting transformations and holds for every finite order of powers.

Our common proof starts with a direction-dependent polynomial label on an integer lattice. Two paths with common endpoints produce integer cancellation in all individual time marginals but a nontrivial sum of labels. For the tensor estimate needed here, ordinary marginal cancellation is insufficient; we use a lower-central-series lifting to make those cancellations ordered, exactly the hypothesis of Braverman--Minzer~\cite[Definition 2.2 and Lemma 3.5]{BM}. In the recurrence branch the density Hales--Jewett theorem supplies a uniform nonnegative recurrence average before labels are selected. In the convergence branch a shared real parameter produces underlying convolution laws converging at all finite orders, and a random-multiplier variant of label conditioning changes power averages only by a small norm error. A mixed-radix encoding gives one commuting witness for all allowed finite sums within each construction. Passing from weighted distributions to disjoint unweighted samples with a full-prefix estimate, and then to a single-event corner divergence, is essential in the second branch. These ingredients distinguish the two conclusions even though they exploit the same finite algebra.

\section{Main theorems}
\begin{theorem}[Quantitative recurrence separation]\label{th:rec}
For every \(0<\beta<1/12\) and every \(F:\N\to\N\) there exist a strictly increasing sequence \(R=(r_j)_{j\ge1}\subset\N\), divided into finite successive blocks, with \(r_1>F(1)\), \(r_{j+1}-r_j>F(j)\), such that
\begin{enumerate}
\item for every \(k\ge1\) and \(0<\delta\le1\) there exists \(c(k,\delta)>0\) with the following uniform property: for every probability-preserving invertible \(T\) and \(\mu(A)\ge\delta\), each sufficiently late block contains some \(r_j\) satisfying
\[
\mu\left(\bigcap_{i=0}^k T^{-ir_j}A\right)\ge c(k,\delta).
\]
The starting block depends only on \(k,\delta\), not on \(T,A\).
\item There are jointly ergodic commuting generators \(S_1,S_2\) of a probability-preserving \(\Z^2\)-action and an event \(E\) with \(\nu(E)\ge\beta\) such that
\[
\nu(E\cap S_1^{-n}E\cap S_2^{-n}E)=0\quad(n\in R\cup(-R)).
\]
\end{enumerate}
\end{theorem}
For any finite integer pattern, include zero and translate the set of positions to lie in \([0,k]\), with \(k\) its span. Recurrence for this consecutive interval implies the claimed recurrence for the original pattern by translating the base point and dropping unused positions. Repeated positions cause no change. Thus the assertion applies to every finite integer pattern, with lower bound depending on its span and the event measure. It also gives finite simultaneous recurrence requirements: form the product of finitely many systems with the product event (whose measure is the product of the individual measures), use a consecutive pattern containing the shifted positions of every required pattern, and project back. The common lower bound and starting block now depend only on the maximum span and that product measure. On the commuting side we may add further commuting generators (for example repeated ones); an intersection retaining the first two corner factors still vanishes. A product with the free weakly mixing Bernoulli \(\Z^2\)-action can make the jointly ergodic witness free without affecting any of its corner probabilities. No lower bound for the Cesàro average of those recurrence correlations is implied.

\begin{theorem}[Norm convergence separation]\label{th:convsep}
For every \(F:\N\to\N\), there is a strictly increasing sequence \(a_j\) of positive integers with \(a_1>F(1)\), \(a_{j+1}-a_j>F(j)\), such that
\begin{enumerate}
\item for every invertible probability-preserving \(T\), every finite list \(c_1,\ldots,c_\ell\in\Z\) and all bounded measurable \(f_1,\ldots,f_\ell\),
\[
\frac1J\sum_{j=1}^J\prod_{i=1}^{\ell} T^{c_i a_j} f_i
\quad\text{converges in }L^2;
\]
\item there are jointly ergodic commuting invertible probability-preserving \(S_1,S_2\) and a positive-measure event \(E\) for which
\[
\frac1J\sum_{j=1}^J\nu(E\cap S_1^{-a_j}E\cap S_2^{-a_j}E)
\quad\text{does not converge}.
\]
\end{enumerate}
The sequence can be chosen with every \(a_j\equiv1\pmod3\).
\end{theorem}
Thus even the weak pairing against \(1_E\) of the corresponding commuting two-function averages fails to converge. The sequence is chosen once for all systems and all finite coefficient lists; convergence is along \emph{every} prefix of its strictly increasing ordering, not merely at selected block endpoints. Its residue class also shows it is not a recurrence sequence: on the uniform three-point cycle, a singleton event has zero intersection with its translate by every \(a_j\). Theorems~\ref{th:rec} and~\ref{th:convsep} therefore give two genuinely different sequences. The recurrence density \(1/12\) is sharp only within the three-projection circular avoidance method used in the first construction, as quantified below; no sharp global corner-density obstruction or pointwise convergence result is asserted.

\section{A shared finite direction label}\label{sec:directions}
Use \(e(t)=\exp(2\pi it)\) and \(e_p(t)=e(t/p)\) for \(t\in\Fp\). First fix \(k\ge2\) and distinct positions $0=a_0<a_1<\cdots<a_k$. Fix an odd prime $p$ not dividing
\[
 L\prod_{2\le l<k}(2^l-2),\qquad
 L=\prod_{0\le i<j\le k}(a_j-a_i).
\]
These are finitely many exclusions. Set \(d=2p-2\), let \(u=(1,\ldots,1)\in\Z^d\), and \(\mathcal V=\{e_1,\ldots,e_d,u\}\) where \(e_i\) are coordinate vectors. Let \(Q\) be the elementary symmetric polynomial of order \(p\) in \(d\) variables over \(\Fp\).

\begin{lemma}\label{direction}
For \(x\in\Z^d\), \(s=t v\), \(v\in\mathcal V\), \(t\in\Z\), one has in \(\Fp\)
\[
 Q(x+s)-Q(x)-\nabla Q(x)\cdot s
 =Q(s)=\begin{cases}0,&v=e_i,\\ t,&v=u.\end{cases}
\]
Identifying the additive group \(\Fp\) with \(p^{-1}\Z/\Z\subset\R/\Z\) by \(t\bmod p\mapsto t/p\bmod1\), independently of the integer representative, the circular functions \(A(x,y)=Q(x)/p\) and
\(B(x,y)=-\nabla Q(x)\cdot y/p\) satisfy
\[
 A(x+s,y)-A(x,y)+B(x,y+s)-B(x,y)=Q(s)/p \quad\text{in }\R/\Z.
\]
\end{lemma}
\begin{proof}
For a coordinate direction, \(Q\) is affine separately in each variable. Along \(u\), the coefficient of \(t^m\) in \(Q(x+tu)\) is
\(\binom{p-2+m}{m}e_{p-m}(x)\).
For \(2\le m\le p-1\) the numerator of the binomial contains \(p\), with denominator prime to \(p\). The final coefficient \(\binom{2p-2}{p}\) is one in \(\Fp\) by comparing coefficients of \(z^p\) in
\((1+z)^{2p-2}=(1+z^p)(1+z)^{p-2}\).
The linear term is the indicated gradient, and \(t^p=t\) in \(\Fp\). The circular identity follows by inserting these terms. This proves the same identities for all integer multipliers, not just a finite set.
\end{proof}

We construct a finite table of rows \((x+a_i s)_{i=0}^k\), where \(s\) is on one of these lines and the associated label is \(Q(s)\). We need an integer combination of rows which cancels at each column and letter but has nonzero summed label. For details, consider \(V=(X^{a_i t})_{0\le i,t\le k}\), \(m=k(k+1)/2\), and set
\[
 D(X)=\frac{\det V}{(X-1)^m},\qquad
 C_t(X)=\frac{\det V_t}{(X-1)^m},
\]
where the \(t\)-th column of \(V_t\) is replaced by \((a_i(X-1))_i\).
The Vandermonde identity gives
\[
 \det V=\prod_{0\le i<j\le k}(X^{a_j}-X^{a_i})
 =\prod_{i<j}X^{a_i}(X^{a_j-a_i}-1).
\]
Thus \(D(X)=\prod_{i<j}X^{a_i}\frac{X^{a_j-a_i}-1}{X-1}\) is an integer polynomial and \(D(1)=\prod_{i<j}(a_j-a_i)=L\).
All divided determinants are integral polynomials: expand each entry \(X^{a_i t}=(1+(X-1))^{a_i t}=\sum_{h\ge0}\binom{a_i t}{h}(X-1)^h\). Its order-\(h\) coefficient \(\binom{a_i t}{h}\) is a polynomial of degree at most \(h\) in the row parameter \(a_i\), including the replacement column whose only nonzero coefficient has order one and degree one. If the selected orders are arranged \(h_0\le\cdots\le h_k\), a nonzero determinant requires \(h_j\ge j\), since otherwise the first \(j+1\) selected columns belong to a space of dimension at most \(j\). The total order is therefore at least \(m\). Division by a monic polynomial preserves integral coefficients. One can use the uniform degree bound \(H=1+(k+1)^2 a_k\) for \(D,C_t\), since this exceeds the sum of the maximum powers of \(X\) in the original columns and replacement. Cramer's rule, followed by the zero-th row and differentiation at one, gives
\begin{equation}\label{cramer}
 \sum_{t=0}^k C_t(X)X^{a_i t}=a_i(X-1)D(X),\qquad
 \sum_t C_t=0,\qquad \sum_t t C_t(1)=L.
\end{equation}
The final formula follows by subtracting the derivative of the zero-th row identity from that of any positive-position row and dividing by its positive position.

Work now in the group algebra of \(\Z^d\), writing \(X^z\) for its monomials and \(Z_v=X^{Lv}\). Put \(P=\prod_{v\in\mathcal V}D(Z_v)\). To an oriented grid segment from \(r\) to \(r+Lv\), assign the coefficient of \(X^x\) in
\[
 X^r C_t(Z_v)\prod_{w\ne v}D(Z_w)
\]
to the row with base \(x\) and step \(s=tLv\), for each \(0\le t\le k\). The coefficient generating function of its \(i\)-th marginal, by \eqref{cramer}, is \(a_i P(X^{r+Lv}-X^r)\). Thus the difference of the single diagonal segment from \(0\) to \(Lu\) and the coordinate path from \(0\) to \(Lu\) has every marginal zero. By Lemma~\ref{direction} only the diagonal segment has nonzero label. Its label sum modulo \(p\) is
\[
 L^{d} \sum_t Lt C_t(1)=L^{d+2}\ne0.
\]
All rows are finite in number; their letters are in \(L\Z^d\) with sup norm at most \(M=(2H+1+ka_k)L\). Indeed at most two direction polynomials contribute to any coordinate, each degree at most \(H\), the initial point of any path segment contributes at most \(L\), and the \(i\)-th letter adds a coordinate of magnitude at most \(ka_k L\). Each step multiplier is at most \(kL\) in absolute value.

Enlarge this to a table containing every row with \(x\in[-B,B]^d\cap\Z^d\), \(s=t v\), \(v\in\mathcal V\), \(|t|\le B\), where \(B=M+(1+a_k)L\). Include the base row \((0,0)\), of label zero. Let \(B_i=[-M,M]^d\cap L\Z^d\) be the chosen letters in each column (all occur using zero steps). In the two-column incidence graph for \(i\ne j\), all letters of \(B_i\) are connected to zero. To move from \(z\) to \(z+Le_h\) within this grid box, first use the zero-step row, then the row
\[
 s=\frac{L}{a_i-a_j}e_h,\qquad x=z-a_j s .
\]
The \(j\)-letter of the latter is \(z\), the \(i\)-letter is \(z+Le_h\). The multiplier is integral by the choice of \(L\), and \(\|x\|_\infty\le M+a_k L\). The grid box is connected by such signed coordinate moves, so all relevant letters are reachable.

\section{Ordered cancellation and tensor decay}\label{sec:ordered}
We verify the precise ordered cancellation input for the finite table. For each column \(i\), let its alphabet generate a free group on symbols \([z]\). Normalize \(g_{i,z}=[z][0]^{-1}\), so \(g_{i,0}=1\) and the other normalized letters freely generate a subgroup (the change of free basis is reversible after keeping \([0]\)). Let \(F_i\) be the group generated by normalized letters from \(B_i\). Introduce an abstract free generator \(b_e\) for every row and maps \(\pi_i(b_e)=g_{i,e_i}\), \(\lambda(b_e)=Q(s_e)\) into the column groups and the additive field, respectively. Taking the product of powers \(b_e^{n_e}\) with the signed coefficients just constructed gives a word whose label is nonzero and whose column images are in the commutator subgroups of \(F_i\).

For any group \(G\) use \(\gamma_1G=G,\ \gamma_{l+1}G=[\gamma_lG,G]\). Under the endomorphism sending every free generator to its square, the induced homomorphism of \(\gamma_l F_i/\gamma_{l+1}F_i\) is multiplication by \(2^l\). To see this, the quotient is generated by iterated commutators of length \(l\) in generators. The commutator identities
\([ab,c]=a[b,c]a^{-1}[a,c]\) and
\([a,bc]=[a,b]b[a,c]b^{-1}\)
with \([a,b]=aba^{-1}b^{-1}\) give additivity in each entry modulo the next lower-central term. Induction on length yields one factor two per entry, and generation follows by applying the same identities to products of generators and their inverses. If the current word is \(w\) with all projections in \(\gamma_l\), replace it by
\(\sigma(w)w^{-2^l}\), where \(\sigma\) squares each row generator, not the whole word. This enters \(\gamma_{l+1}\) in every column, and multiplies the total label by \(2-2^l\). Iterate for \(2\le l<k\), preserving nonzero label by the choice of \(p\). When \(k=2\) this iteration is empty, since all projections already lie in \(\gamma_2 F_i=[F_i,F_i]\), and the corresponding exclusion product for \(p\) is empty.

For each \(i\ne j\), the incidence paths proved above allow every normalized generator of \(F_i\) to be lifted to a word with trivial \(j\)-projection. Indeed a path step \(z\to z'\) using rows \(e,e'\) with identical \(j\)-letter gives \(b_{e'}b_e^{-1}\), whose \(i\)-projection is \(g_{i,z'}g_{i,z}^{-1}\). Successive left multiplication telescopes from the base letter; products and inverses then lift any word in \(F_i\). To isolate an element of \(\gamma_k F_i\), list the other \(k\) columns and for \(h_1,\ldots,h_k\in F_i\) choose lifts with the respective other projections identity. Their left-nested commutator has \(i\)-projection \([[\cdots[h_1,h_2],h_3],\ldots,h_k]\), every other projection identity, and label zero since \(\lambda\) takes values in an abelian group and hence vanishes on commutators. Such commutators generate \(\gamma_k F_i\): the family with arbitrary group entries is closed under conjugation, so induction using the two commutator identities reduces products of lower-level generators to products and conjugates of these commutators. Correct every column image of the constructed word using such lifts of its inverse. The resulting word has trivial projections and nonzero label. Expanding each \(b_e\) as row \(e\) followed by the inverse base row, with reversed order for an inverse, now yields a signed word of ordinary table rows with all column words freely cancelling and total label nonzero.

For precision, in the generalized XOR game of Braverman and Minzer~\cite[Definitions 2.1--2.2]{BM}, a challenge consists of its column letters and an additive right-hand side in \(\Fp\), sampled with a probability distribution on the finite labeled table. The players, one for each column, answer elements of \(\Fp\) whose sum is tested against that right-hand side. An ordered contradiction is a finite list of supported challenges \(e^{(1)},\ldots,e^{(L_*)}\) and signs \(\varepsilon_j=\pm1\) for which
\[
 \prod_{j=1}^{L_*}[e_i^{(j)}]^{\varepsilon_j}=1
 \quad\text{as a freely reduced word for every }0\le i\le k,\qquad
 \sum_{j=1}^{L_*}\varepsilon_j Q(s^{(j)})\ne0\quad\text{in }\Fp .
\]
The product condition is in the free group on the letters of the indicated column; adjacent mutually inverse symbols cancel in their actual order. The sum condition is equivalent to the signed product of the right-hand-side characters differing from one. We identify the \(k+1\) columns with the \(k+1\) players and the label \(\lambda(e)=Q(s_e)\) with the right-hand side. The row distribution on our finite table is strictly positive, so all challenges used by our constructed word are in its support, and the preceding word has exactly these two properties.

The following bound is then the tensorized ordered-contradiction lemma of Braverman and Minzer~\cite[Lemma 3.5]{BM}. For any strictly positive probability on the finite table, there is \(\rho<1\) such that for independent rows \(e^1,\ldots,e^r\), arbitrary \(c_l\in\Fp\), and arbitrary complex functions \(g_i\) of modulus at most one,
\begin{equation}\label{tensor}
 \left|\E e_p\left(\sum_l c_l Q(s_l)\right)
       \prod_{i=0}^k g_i(e_i^1,\ldots,e_i^r)\right|
       \le\rho^{\#\{l:c_l\ne0\}}.
\end{equation}
The cited lemma already allows complex functions bounded in modulus by one; it is not restricted to unit-modulus functions. If one formulates the bound only for unit-modulus functions, the same bound on the closed unit disks follows by multilinearity and expressing a disk value as a convex combination of circle values independently at each letter tuple. In the lemma's proof successive conditional Cauchy--Schwarz gluings remove the columns having lexicographically maximal prefix reduction length, and keep two copies of the other columns; the label becomes the difference of the two labels. The ordered contradiction survives and the maximum length sequence strictly decreases. At the terminal table without columns the label is not constant, so each nonzero field character has mean of modulus strictly smaller than one. Tensorization and the finite number of square-root losses give \eqref{tensor}; we invoke this external result rather than replacing it by an ordinary marginal-cancellation bound, which would not suffice.

\section{Label selection for recurrence and convergence}\label{sec:labels}
The finite table constructed above can be projected onto any initial segment retaining at least two columns. The signed row word still reduces to the empty word in each retained column and has the same nonzero total label. Its row probability is the pushforward of any original full-support probability, and the label remains determined by the row when columns zero and one (or any two different positions) are retained. Thus for each required smaller order the ordered-cancellation estimate \eqref{tensor} holds for the projected table as well.

We now give the uniform recurrence argument needed for a finite table with positions \(0=a_0<a_1<\cdots<a_k\), \(k\ge2\), admitting \eqref{tensor}. Let \(D\subset\Z^d\) be its finite set of steps, containing zero and with \(q(0)=0\); each step appears as a row. The label \(q(s)\in\Fp\) records the step. Choose any fully supported probability \(\nu_0\) on \(D\), and for \(0<\vartheta\le1\) put
\(\nu_\vartheta=(1-\vartheta)\delta_0+\vartheta\nu_0\).
There exists a table row probability lifting each such step probability and positive on every row, by giving every row with a particular step a positive proportion of that step's mass.

\begin{lemma}\label{finite}
For every \(0<\delta\le1\) and fixed table as above, all sufficiently large \(r\) have the following property. For every label \(b\in\Fp\), every probability-preserving \(\Z^{dr}\)-action \(V\), and every event \(A\) with \(\mu(A)\ge\delta\), some
\[
 h\in D^r\setminus\{0\},\quad \sum_{l=1}^r q(h_l)=b,
\]
satisfies
\[
 C(h):=\int\prod_{i=0}^k 1_A(V^{a_i h}x)\,d\mu(x)
     \ge c_k(\delta)>0 .
\]
The constant \(c_k(\delta)\) can be chosen independently of the table, the prime, the positions and the system; the lower threshold on \(r\) can depend on the table and \(\delta\).
\end{lemma}
\begin{proof}
Choose \(M\) so that density Hales--Jewett~\cite[Theorem 1.4]{DHJ} applies to the alphabet \(\{0,\ldots,k\}\) in dimension \(M\) at density \(\delta/2\). Randomly and independently assign each of the \(r\) coordinates to one of \(M\) groups and draw each step from \(\nu_0\). Define \(h^{(j)}\in D^r\) by putting the drawn steps into group \(j\) and zeros elsewhere. For any fixed assignment and steps, consider the collection of points
\[
 V^{\sum_{j=1}^M a_{w_j}h^{(j)}}x,\qquad
 w\in\{0,\ldots,k\}^M.
\]
The average over the base point \(x\) of the proportion of these words whose points lie in \(A\) is \(\mu(A)\ge\delta\), since each shift is measure preserving. If the set of base points where the proportion is at least \(\delta/2\) had measure less than \(\delta/2\), this average would be less than \(\delta/2+\delta/2=\delta\). Thus at least \(\delta/2\) of the base points have a good word set of density at least \(\delta/2\), which contains a combinatorial line. A line is specified by nonempty wildcard positions \(J\subset\{1,\ldots,M\}\) and fixed letters elsewhere; there are at most \((k+2)^M\) choices. For a given line, the probability all its vertices lie in \(A\) equals \(C(\sum_{j\in J} h^{(j)})\), by shifting the common base by the sum of fixed positions and using invariance. Taking a union bound over lines, then averaging the independent group choices and steps, shows
\begin{equation}\label{DHJbound}
 \max_{1\le l\le M}\E_{h\sim\nu_{l/M}^{\otimes r}} C(h)
   \ge \eta:=\frac{\delta}{2(k+2)^M}.
\end{equation}
Indeed for any fixed nonempty \(J\), its sum has independent coordinates distributed as \(\nu_{|J|/M}\); no nonemptiness of any random group is assumed.

For each \(\vartheta=l/M\), choose the positive table lift of \(\nu_\vartheta\). Draw \(r\) independent rows with base points \(x_l\) and steps \(s_l\), so the vector \(h=(s_l)_l\). For each fixed sample, applying the common shift \(V^{(x_l)_l}\) inside the integral preserves \(C(h)\). It makes the \(i\)-th column function at each base point a function of only the vector of that column's letters \(x_l+a_i s_l\). Hence \eqref{tensor}, integrated in the base point, gives for every \(\lambda\ne0\)
\[
 \left|\E_{h\sim\nu_\vartheta^{\otimes r}}
        e_p\big(\lambda\sum_l q(h_l)\big)\,C(h)\right|\le\rho^r
\]
where \(\rho<1\) is a common maximum over the finitely many choices of \(\vartheta\). The same estimate holds with \(C=1\). For the event
\(\mathcal S_b=\{h:\sum_lq(h_l)=b\}\),
finite Fourier inversion yields
\begin{align*}
 \big|\E 1_{\mathcal S_b}C-p^{-1}\E C\big|&\le\rho^r,\\
 \big|\Pr(\mathcal S_b)-p^{-1}\big|&\le\rho^r .
\end{align*}
Take \(r\) large enough that \(\rho^r\le\eta/(4p)\) and \(\nu_\vartheta(0)^r\le\eta/(4p)\) for every \(\vartheta\). The latter is possible since the nonzero total label in the ordered word implies the table includes a nonzero step. Select a value of \(\vartheta\) attaining \eqref{DHJbound}. For each \(b\) the mass of \(C\) on \(\mathcal S_b\setminus\{0\}\) is at least \(\eta/(2p)\), after subtracting the mass of the all-zero vector (at most \(\eta/(4p)\)). The probability of the set is at most \(2/p\). Its conditional average is at least \(\eta/4\), so at least one point has \(C(h)\ge \eta/4\). This proves the assertion with \(c_k(\delta)=\eta/4\), which depends only on the alphabet size and \(\delta\). All table-dependent choices of \(r\) precede choice of the system or event.
\end{proof}

The same argument controls averages of products with complex bounded inputs, not just nonnegative indicator correlations. Specifically the scalar Fourier cancellation bound remains valid for \(C(h)=\int\prod_i V^{a_i h}f_i\), \(|f_i|\le1\). Pairing an average with a bounded test at position zero gives the \(L^1\) comparison of the conditioned and unconditioned law, at most \(4p\rho^r\) if \(p\rho^r\le1/2\); its squared \(L^2\) comparison is at most \(8p\rho^r\) because the difference is bounded by two. This uniform estimate compares two laws at a finite stage, rather than implying convergence or a sequence-wide lower Cesàro bound.

\subsection{Uniform conditioning with random multipliers}
\begin{lemma}[Uniform conditioning]\label{condition}
For the consecutive-position table \(0,1,\ldots,k\), draw the \(r\) step directions \(s_l\) from the marginal of the fixed full-support table law and independently choose integers \(t_l\) uniformly in initial intervals \([1,H_l]\) of arbitrary positive lengths. Put \(h=(t_l s_l)_l\) and \(b(h)=\sum_l t_lQ(s_l)=\sum_lQ(h_l)\in\Fp\), where the equality follows from Lemma~\ref{direction}. Hence the label is a function of the effective vector rather than of its particular representation by multiplier and direction. For any linear integer map \(\phi:\Z^{dr}\to\Z\) and offset \(c\), let \(n=c+\phi(h)\). With \(\tau=(1+\rho)/2<1\), if \(p\tau^r\le1/2\), then
\[
 \left|\Pr(b(h)=b)-p^{-1}\right|\le\tau^r
\]
for every \(b\in\Fp\). Replacing the law by its conditioning on any such label changes every norm average
\(\E\prod_i T^{a_i n} f_i\), with \(|f_i|\le1\) and integer positions of span at most \(k\) after including zero, by at most \(\sqrt{8p\tau^r}\) in \(L^2\), uniformly in the offsets, maps, intervals and systems.
\end{lemma}
\begin{proof}
First fix the multipliers. For \(C(n)=\int\prod_{i=0}^k T^{in} f_i\,d\mu\), absorb \(ic\) into the input functions. In each row sample simultaneously shift the integration base by \(\phi((t_l x_l)_l)\), which does not change its value. For a fixed base point each column function now reads only its vector of letters \(x_l+is_l\), since its exponent is \(\phi((t_l(x_l+is_l))_l)\). Thus \eqref{tensor} with coefficients \(\lambda t_l\) bounds
\[
 |\E e_p(\lambda b(h))C(n)|\le\rho^{\#\{l:p\nmid t_l\}}\quad(\lambda\ne0).
\]
Exactly \(\lfloor H_l/p\rfloor\) of the integers in \([1,H_l]\) are multiples of \(p\). Thus a uniform choice is nonzero modulo \(p\) with probability \(1-\lfloor H_l/p\rfloor/H_l\ge1-1/p\ge1/2\), for every positive integer \(H_l\) (and the probability is one if \(H_l<p\)). Averaging the independent multipliers gives \(\tau^r\). Character inversion gives the probability bound (use \(C=1\)) and
\(\left|\E 1_{\{b(h)=b\}}C(n)-p^{-1}\E C(n)\right|\le\tau^r\).
The conditioning event has probability at least \(1/(2p)\); subtracting the unconditional expectation after dividing yields error \(\le4p\tau^r\). Pairing a product average with an arbitrary bounded test of modulus at most one includes position zero. Translate all positions by their common minimum using invariance of the scalar integral, fill gaps by ones and combine coincident positions. The scalar bound therefore gives the \(L^1\) error by duality; the difference has absolute value at most two, so its squared \(L^2\) norm is at most twice its \(L^1\) norm. Finally the result is uniform in all outer data: if these determine the offset, lengths, map, or label, the error estimate applies separately before integrating their unchanged marginal. The conditioning must be on directions and multipliers jointly, not on directions after fixing arbitrary multiples divisible by \(p\).
\end{proof}

\section{One integer encoding of labeled finite blocks}\label{sec:embedding}
The directional increment is an identity at each base point, rather than a correlation bound for an individual block. This permits the labels of all finite prefixes to be realized additively in one commuting system after encoding the vectors as integers. We need two versions of its consequence: a forbidden-corner event and a phase estimate, obtained from the same geometry but used in separate constructions.

\begin{lemma}[Mixed-radix embedding]\label{embed}
Suppose \(S_j\subset\Z^{m_j}\), \(j\ge1\), are finite sets containing zero. For each \(j\), let \(A_j,B_j\) be circular functions on \(\Z^{m_j}\times\Z^{m_j}\) and \(q_j:S_j\to\R/\Z\) satisfy for every allowed step \(h\) and every \(x,y\)
\begin{equation}\label{eq:jointincrements}
A_j(x+h,y)-A_j(x,y)+B_j(x,y+h)-B_j(x,y)=q_j(h).
\end{equation}
Given \(\epsilon>0\), there are integer linear maps \(\phi_j\) that encode every finitely supported sequence of allowed vectors injectively, by \(n=\sum_j\phi_j(h_j)\).
For \(0<w<1/3\), one can obtain a probability-preserving \(\Z^2\)-action and an event \(E\) of measure at least \((1-\epsilon)3w^2/4\), such that simultaneously for all these finite sequences,
\[
\left\|\sum_j q_j(h_j)\right\|_{\mathbb T}\ge 3w/2
\quad\Longrightarrow\quad
\nu(E\cap S^{-n}E\cap T^{-n}E)=0.
\]
Alternatively, on a compact symbolic probability-preserving commuting system one obtains three functions \(g_0,g_1,g_2\) of modulus one with
\begin{equation}\label{phase}
\left|\int g_0 S^n g_1 T^n g_2\,\dd\nu-e\left(\sum_j q_j(h_j)\right)\right|\le2\epsilon
\end{equation}
for every permitted finite sum. Both conclusions may use the same positional maps but do not require the same probability system or ergodic component. Blank digits with zero increment and label may be inserted. The positional maps can be chosen to enforce prescribed lower bounds on selected positional values and, in the single-block or grouped ordering schemes below, arbitrary successive time gaps.
\end{lemma}
\begin{proof}
Arrange all coordinates in one infinite list, with \(H_l\ge1\) bounding the absolute value of the \(l\)-th allowed digit. Select integers \(b_l>4H_l+1\) (radices) with \(\sum_l4H_l/b_l<\epsilon\). Choose \(P_1\ge1\), and define positions recursively by \(P_{l+1}=b_lP_l\). Put
\[
\phi_j(h_j)=\sum_{l\text{ in block }j}(h_j)_lP_l .
\]
If two finite vectors differ in highest digit \(l\), the lower digits contribute a difference of modulus less than
\[
\sum_{i<l}2H_iP_i<\tfrac12\sum_{i<l}(P_{i+1}-P_i)
< P_l/2 .
\]
The highest-digit contribution has modulus at least \(P_l\), so the sign is governed by that digit and the total modulus exceeds \(P_l/2\). This proves injectivity for all finite prefixes (by trailing zeros also between prefixes) and the ordering estimate. In particular any nonzero vector within one block with first position \(l_0\) has image of modulus at least \(P_{l_0}/2\), whereas any finite selection in preceding coordinates has modulus less than \(P_{l_0}/4\), by the same estimate without the factor two. Increasing selected position values by increasing the preceding radix or \(P_1\) gives the desired additional lower bounds without changing earlier images or increasing no-carry losses.

Take a finite prefix ending at position \(L_0\). Work first on two independent uniform integer coordinates \((X,Y)\) modulo \(P_{L_0+1}\). Interpret their digits in the usual mixed-radix representation; the least residue modulo \(P_1\) is unused. Every digit is uniform on \(\{0,\ldots,b_l-1\}\). A base point is good if no digit of either integer lies in its first or last \(H_l\) possibilities. By the union bound the bad measure is at most \(\sum_{l\le L_0}4H_l/b_l<\epsilon\). At a good base point each digit lies in \(\{H_l,\ldots,b_l-1-H_l\}\), which is nonempty since \(b_l>4H_l+1\). Each permitted prefix shift has absolute digit size at most \(H_l\), so addition leaves each digit in \(\{0,\ldots,b_l-1\}\) without carry, borrow, or wraparound at the top digit modulo \(P_{L_0+1}\). Thus the sums \(A=\sum_j A_j(x_j,y_j)\), \(B=\sum_j B_j(x_j,y_j)\) of the extracted block digits satisfy
\[
A(X+n,Y)-A(X,Y)+B(X,Y+n)-B(X,Y)=\sum_j q_j(h_j)
\]
at every good base point for every permitted prefix shift; the sums of circular functions are defined on all points of the periodic grid, not only good points.

For the forbidden event take the open centered hexagon
\[
\mathcal H_w=\{(a,b)\in\mathbb T^2:\|a\|,\|b\|,\|a+b\|< w/2\}.
\]
Since \(w<1/3\), the third constraint removes two right triangles of legs \(w/2\) from the square of side \(w\) under the real coordinate representatives, giving area \(3w^2/4\). Average translations \(c=(c_1,c_2)\in\mathbb T^2\). For some \(c\), the good points with \((A,B)\in c+\mathcal H_w\) have density at least the good-point proportion times this area. Set this to be the event in the periodic plane. If a corner at \(n\) has all three points in that event, at the initial point \(A+B\) has distance \(<w/2\) from \(c_1+c_2\); at the first shifted point \(A\) has distance \(<w/2\) from \(c_1\); at the second shifted point \(B\) has distance \(<w/2\) from \(c_2\). Subtract the initial sum from the first two quantities: the centers cancel, so the circuit increment is of distance \(<3w/2\) from zero. By the good initial point property the increment equals the sum of labels. A shift in the forbidden range therefore has zero corner count.

For the phase estimate, take instead the three functions \(g_0=e(-A-B)\), \(g_1=e(A)\), \(g_2=e(B)\) on the same periodic grid. Their corner product at a good initial point is exactly \(e(\sum_j q_j(h_j))\) by \eqref{eq:jointincrements}, while at a bad point both terms have modulus one. Thus the periodic scalar expectation has the stated \(2\epsilon\) error, simultaneously for all allowed shifts of that prefix.

For each construction put the periodic pattern into its compact metric bilateral \(\Z^2\) shift space (binary alphabet for the event, \((\mathbb S^1)^3\) for the phase functions), with the law of a uniformly chosen translate. The laws are jointly shift-invariant and have subsequential weak limits as prefixes grow. Each fixed corner probability or phase correlation is an integral of a continuous cylinder function. A fixed finite sum occurs in every sufficiently long prefix; thus its zero or approximation property persists in the limit under the two coordinate shifts. The origin indicator or the three origin coordinate functions give the corresponding common systems and functions. This completes both constructions. In the event case all forbidden times are countable, so the usual joint ergodic decomposition on this standard symbolic space preserves the zero conditions on almost every component. Any strictly smaller density target than the obtained measure can be retained by selecting a component with event measure at least that target.
\end{proof}

Two ordering schemes follow from the highest-digit estimate in the lemma. If the sets \(S_j\) are symmetric and only nonzero single-block steps are used, their positive images come in strictly increasing separated blocks. Within a block the least possible difference between unequal images exceeds half its first positional value, and the difference from earlier blocks exceeds a quarter of that value. A bound on the cardinality of the block (for example \(|S_j|\)) fixes an upper bound on every possible global index up to that block. Choosing its first positional value larger than four times the largest required gap up to that bound assures all the prescribed gap inequalities, including the initial one.

In the grouped construction below, between successive effective blocks insert a blank ordering digit with positive terminal value. Let \(P_j^{\rm ord}\) be its position value. Each number in output block \(j\) has positive current terminal digit and zeros above it, so it is positive and exceeds all numbers from previous output blocks. Within a group with fixed current terminal digit, choose the preceding ordering digit to be distinct for each sample. The highest differing digit between two such samples is then \emph{at least} this preceding ordering digit (it can instead be a later effective digit); their difference exceeds \(P_{j-1}^{\rm ord}/2\). Across groups within a block it exceeds \(P_j^{\rm ord}/2\), and across consecutive output blocks the later block has the new positive highest digit. If \(b_j\) is a preassigned upper bound on output size of block \(j\), it suffices to choose
\[
P_{j-1}^{\rm ord}>4\max_{1\le l\le1+\sum_{i\le j} b_i}(1+F(l))
\]
for all output blocks, adding an initial blank digit if needed. The factor four leaves room even for the half-position lower bound, ensuring the positive initial term and prescribed gaps without having to know any future actual samples when the positions are set. It is compatible with the small no-carry error since increasing any radix decreases the corresponding bad fraction.

\section{The recurrence sequence}\label{sec:recproof}
Fix \(\beta<1/12\). Choose \(w<1/3\), \(\epsilon>0\) with \((1-\epsilon)3w^2/4>\beta\). At block \(K\ge2\), use the table of Sections~\ref{sec:directions}--\ref{sec:ordered} with positions \(a_i=i\), \(0\le i\le K\). Choose an odd prime \(p_K\) avoiding the finitely many excluded factors and sufficiently large that
\[
 \frac{p_K-1}{2p_K}>\frac{3w}{2}.
\]
Set \(d_K=2p_K-2\), and let \(D_K\) be all steps of its enlarged table, finite and symmetric. For each \(2\le k\le K\), project to its first \(k+1\) columns. As mentioned there, the same signed word remains an ordered contradiction with nonzero label, so Lemma~\ref{finite} applies. For each \(m=1,\ldots,K\) choose the input density \(1/m\). There are finitely many pairs \(k,m\); choose a single sufficiently large number \(r\) of independent copies for all of them. Let
\[
 \mathcal S_K=\left\{h\in D_K^r:\sum_l Q_K(h_l)=(p_K-1)/2
                          \ \text{in }\mathbb F_{p_K}\right\}.
\]
The set is nonempty by Lemma~\ref{finite}, for instance on the constant probability system, and its label is nonzero. In fact for any action of \(\Z^{d_K r}\) and event of measure at least \(1/m\), it contains a time with \(k+1\) consecutive translates of positive intersection at least \(c_k(1/m)\).

Take \(S_K=\mathcal S_K\cup(-\mathcal S_K)\cup\{0\}\), and use the circular functions obtained by summing \(A=Q_K/p_K\) and \(B=-\nabla Q_K\cdot y/p_K\) across the \(r\) copies. Lemma~\ref{direction} proves exactly the hypotheses of Lemma~\ref{embed} for these blocks. Negative steps give opposite labels, since the directional label is linear in its integer multiplier; every nonzero member of \(S_K\) therefore has circle distance \((p_K-1)/(2p_K)>3w/2\) from zero. Apply Lemma~\ref{embed}, using its forbidden-event conclusion and the single-block ordering scheme, to obtain \(\phi_K\), one planar system with density exceeding \(\beta\), and all forbidden single-block times. Because the symmetric step sets contain no nonzero vector with zero image, each positive image set is nonempty. List all positive images from each block in increasing order and concatenate blocks. The embedding assures the prescribed first value, strict order and gaps. Passing to a joint ergodic component retains density at least \(\beta\) and all countably many zero corner probabilities.

For any fixed \(k\ge2,\delta>0\), choose an integer \(m\ge1/\delta\). For every block \(K\ge\max(k,m)\) use the action \(V^h=T^{\phi_K(h)}\) of \(\Z^{d_Kr}\) on the original probability space. It is measure preserving since \(\phi_K\) is an integer homomorphism. The finite step assertion at \(k,m\) produces \(h\in\mathcal S_K\) with
\(\mu(\bigcap_{i=0}^k T^{-i\phi_K(h)}A)\ge c_k(1/m)\).
If \(\phi_K(h)<0\), translate the base by the final time and reverse the consecutive progression to obtain the same measure at positive step \(-\phi_K(h)\), which lies among the listed positive images of \(S_K\). Thus every sufficiently late block has the claimed quantitative recurrence. For \(k=1\) use the length-three pattern at \(k=2\) and discard its last event. The choice \(c(k,\delta)=c_k(1/\lceil1/\delta\rceil)\) (and the above case \(k=1\)) is independent of the actual system. This proves Theorem~\ref{th:rec}.

\section{The sharp density of the circular avoidance geometry}\label{sec:sharp-circle}
For the above method the density \(1/12\) is optimal within its specific circular geometry. It is not asserted to be an upper bound for arbitrary corner-avoidance constructions.

\begin{proposition}\label{area}
Let \(U,V,W\subset\mathbb T\) be measurable and suppose \(\xi\notin U+V-W\) for some \(\xi\in\mathbb T\) (ordinary set arithmetic). Then
\[
 \int_{\mathbb T^2}1_U(a)1_V(b)1_W(a+b)\,da\,db\le1/12 .
\]
The constant is attained by the three open centered arcs of length \(1/3\).
\end{proposition}
\begin{proof}
First work in the additive group \(\mathbb F_\ell\) for a prime \(\ell\). For the finite-grid model, replace \(W\) by \(-W\); counting pairs with sum in the original \(W\) becomes counting zero-sum triples. Translation of the missing-value condition remains a missing value for these three sets. The three set sizes can be reordered \(a\le b\le c\), as the zero-sum condition is symmetric. We prove the needed special case of Pollard's inequality~\cite{Pollard}, including the sumset inequality.

For sets \(F,G\) with \(|F|=a\le b=|G|\), \(a+b\le\ell\), and integer \(1\le t\le a\), write \(r=1_F*1_G\). We claim
\begin{equation}\label{pollard}
 \sum_z\min(t,r(z))\ge t(a+b-t).
\end{equation}
Induct on \(a\). For \(t=a\) this follows from \(\sum r=ab\), since \(r\le a\). Otherwise \(a\ge2\) and \(b<\ell\). There is a translate \(F'\) with \(I=F'\cap G\) satisfying \(0<i=|I|<a\): if every intersecting translate were wholly contained in \(G\), then for each \(g\in G,f\in F\) the translate \(F+g-f\) would be contained in \(G\), making every nonzero difference \(f'-f\) a period of \(G\). In a prime cyclic group this forces nonempty \(G\) to be the entire group, contrary to \(b<\ell\). Let \(J=F'\cup G\). Expansion into the common and disjoint parts gives
\[
 1_{F'}*1_G=1_I*1_J+1_{F'\setminus I}*1_{G\setminus I}.
\]
If \(i\ge t\), apply the induction hypothesis to the first term since its smaller size \(i<a\) and sum of sizes remains \(a+b\). If \(i<t\), the first term is pointwise at most \(i\), so
\(\min(t,r_1+r_2)\ge r_1+\min(t-i,r_2)\).
The first term sums to \(i(a+b-i)\); apply induction to the two disjoint complements and \(t-i\le a-i\). The resulting lower bound equals
\(i(a+b-i)+(t-i)(a+b-2i-(t-i))=t(a+b-t)\).
Translation preserves the sum and proves \eqref{pollard}. Taking \(t=1\) gives \(|F+G|\ge a+b-1\) when \(a+b\le\ell\); when \(a+b>\ell\) every point of the group has a representation by the pigeonhole principle. The missing-sum assumption with the third set nonempty now gives \(a+b+c\le\ell+1\) (otherwise the sum of the first two sets cannot avoid the translate of the third).

Put \(s=a+b+c\). If \(c\ge a+b\), the zero-sum count is at most \(ab\le(a+b)^2/4\le s^2/16\). If \(c<a+b\), apply \eqref{pollard} to the two smaller sets: \(\sum_{z\notin-W}\min(t,r(z))\ge t(a+b-t)-tc\). Subtracting this many pairs from \(ab\), the count is at most
\[
 ab-t(a+b-c-t).
\]
Take \(t\) an integer nearest \((a+b-c)/2\). Since \(0<a\le b\le c<a+b\), this midpoint lies in \((0,a/2]\), so a nearest integer is between zero and \(a\), and its distance from the midpoint is at most \(1/2\). If \(t=0\) the direct bound \(ab\) gives the same expression. Completing the square, the count is at most
\begin{align*}
 ab-\tfrac14(a+b-c)^2+\tfrac14
 &=\frac{s^2}{12}
 -\frac12\left((a-s/3)^2+(b-s/3)^2+(c-s/3)^2\right)+\tfrac14\\
 &\le (\ell+1)^2/12+1/4 .
\end{align*}
This bound also covers the previous case. Empty sets contribute zero.

To transfer to the circle, first take compact subsets of \(U,V,W\) with arbitrarily small total measure loss, using regularity of Haar measure. Removing portions of these sets changes the original integral by at most the sum of the three measure losses, by Fubini and translation invariance. Their compact sum-difference set avoids \(\xi\) by a positive distance (empty case is vacuous); enlarge the compact sets slightly to finite unions of open arcs while maintaining a neighborhood of \(\xi\) avoided by their sum-difference. For a prime grid of order \(\ell\), restrict these open arcs to grid points and take the missing element to be a grid point converging to \(\xi\). The finite count bound applies for all large \(\ell\). Divide by \(\ell^2\) and take \(\ell\to\infty\) through primes. The two-dimensional Riemann sums converge to the integral because all boundary discontinuities lie in finitely many vertical, horizontal and diagonal line segments. By domination of the compact-subset integral by the enlarged-set integral, and then arbitrarily small original removal losses, the desired \(1/12\) bound follows. Three centered open arcs of length \(1/3\) have sum-difference avoiding \(1/2\) and the zero sum constraint has hexagonal area \(3(1/3)^2/4=1/12\), proving sharpness.
\end{proof}

\section{Combinatorial consequences}
The result also produces one set of differences with the following two properties: every positive upper Banach-density subset of \(\Z\) contains arbitrarily long progressions with steps in the set, while a subset of \(\Z^2\) of upper Banach density at least \(\beta\) has no corners at any of its positive or negative steps.

For the first claim take the orbit closure of the indicator of the given subset of \(\Z\). Average its translates on intervals realizing its positive upper Banach density, and take a weak limit measure; interval lengths tend to infinity so it is invariant. The origin event has this positive density. Theorem~\ref{th:rec} gives a positive cylinder probability for a progression in every sufficiently late block for a fixed length. A finite cylinder of positive probability in the orbit closure contains a translate of the original indicator (by the definition of closure in the product topology), yielding a progression in the subset. For the planar claim use the jointly ergodic symbolic witness of the theorem. All translates of all forbidden corner cylinders have measure zero, and their countable union still has measure zero. For the square-box averages write \(A_N^{(i)}=N^{-1}\sum_{m=0}^{N-1}S_i^m\), and let \(P_i\) project orthogonally onto the \(S_i\)-invariants. Commutativity and contractivity give, for \(f=1_E\),
\[
\begin{aligned}
 \|A_N^{(1)}A_N^{(2)}f-P_1P_2f\|_2
 &\le\|A_N^{(1)}f-P_1f\|_2\\
 &\quad+\|(A_N^{(2)}-P_2)P_1f\|_2\longrightarrow0
\end{aligned}
\]
by the one-dimensional mean ergodic theorem. The projections commute (as strong limits of commuting averages) and \(P_1P_2\) is the projection onto the jointly invariant subspace. Joint ergodicity identifies the projected indicator with the constant \(\nu(E)\), proving the simultaneous square-box limit. Along a subsequence they converge almost everywhere, by choosing squared errors summable and using Chebyshev and Borel--Cantelli. Any point in this full-measure set also avoiding all forbidden corners then gives a planar subset of upper Banach density at least \(\nu(E)\ge\beta\).

\section{Convergence of parameterized positive convolution averages}\label{sec:parameter}
For the convergence separation, selecting labels without changing a finite power average is not sufficient: the unconditioned laws must themselves converge. We prove a criterion for positive convolution averages in commuting systems, with an order reduction motivated by Walsh~\cite{Walsh} and Zorin-Kranich~\cite[Section 6]{ZK}. The criterion compares different parameters and needs no Følner invariance at a fixed parameter. For \(0<u<1\) let \(\rho_i^u,\gamma_i^u\) be finitely supported probabilities on \(\Z\), pointwise measurable in \(u\), and \(C_i\) nonempty finite integer sets. Write
\[
 \sigma_{r,N,t}^u=\rho_r^u*\cdots *\rho_{N-1}^u*
                      \gamma_N^u*\delta_t,\qquad t\in C_N.
\]
Here and below an empty product of convolutions means \(\delta_0\).
The relevant assumption, with \(\tau_h\) denoting integer translation of a measure, is that for every fixed \(0<u<v<1\)
\begin{equation}\label{absorb}
 \eta_m(u,v):=
 \sup_{\substack{r\le m\le N<M,\ t\in C_N,\ z\in C_M\\
 h\in\operatorname{supp}\sigma_{m,N,t}^u}}
 \|\tau_h\sigma_{r,M,z}^v-\sigma_{r,M,z}^v\|_{\ell^1}
 \ \longrightarrow 0\qquad\text{as }m\to\infty.
\end{equation}

\begin{theorem}\label{conv}
Under \eqref{absorb}, for every fixed commuting invertible probability-preserving system \(T_1,\ldots,T_k\) and bounded \(f_i\), almost every \(u\) has the following property for every starting index \(r\):
\[
 A_{r,N,t}^u(f_1,\ldots,f_k)
 =\E_{n\sim\sigma_{r,N,t}^u}\prod_{i=1}^kT_i^n f_i
\]
converges in \(L^2\) uniformly over \(t\in C_N\) to a limit independent of the terminal choice. Consequently the averaged-in-\(u\) operators converge, with the same terminal uniformity. One may also first fix an auxiliary random path of coefficients and then average over paths, provided the laws are jointly measurable and \eqref{absorb} holds on each path.
\end{theorem}
\begin{proof}
Induct on \(k\), beginning with the constant average for \(k=0\). By homogeneity assume the first \(k-1\) inputs have modulus at most one. The countably generated invariant factor of the specific inputs suffices, and its \(L^2\) is separable; for the argument below fix also the last input in this factor. The averages are contractions as linear operators in the last argument, denoted \(g\).

For each \(v\) let \(\mathcal D_v\) be the set of weak subsequential \(L^2\) limits, as \(M\to\infty\), \(z\in C_M\), of
\begin{equation}\label{dual}
 R_M=\E_{s\sim\sigma_{r,M,z}^v}
     T_k^{-s}\phi_M\prod_{i<k}(T_iT_k^{-1})^s\overline{f_i},
 \qquad |\phi_M|\le1 .
\end{equation}
All these functions and their weak limits have modulus at most one (the closed unit ball of \(L^\infty\) is convex and weakly closed in \(L^2\)). With inner product linear in the first argument, \(\langle A^v_{r,M,z}(g),\phi_M\rangle=\langle g,R_M\rangle\). If \(g\perp\mathcal D_v\), the averages \(A^v_{r,M,z}(g)\) tend to zero in \(L^1\) uniformly over \(z\in C_M\) as \(M\to\infty\): otherwise select indices with \(L^1\) norm bounded below, choose \(|\phi_M|\le1\) realizing that norm, and extract a weak subsequence of \eqref{dual}, contradicting orthogonality to \(\mathcal D_v\). This also gives \(L^2\) convergence to zero for arbitrary \(g\in L^2\). Indeed for any \(B>0\),
\[
 |A(g)|\le B+\E_{n\sim\sigma}T_k^n(|g|1_{|g|>B}),
\]
where the second term has \(L^2\) norm at most \(\|g1_{|g|>B}\|_2\). Multiplying by \(|A(g)|\), integrating and using \(ab\le(a^2+b^2)/2\) gives
\(\|A(g)\|_2^2\le2B\|A(g)\|_1+\|g1_{|g|>B}\|_2^2\).
First let the average index grow and then \(B\to\infty\).

We next prove that each fixed \(R\in\mathcal D_v\) is a convergent input for almost every lower parameter \(u<v\). Choose a subsequence producing \(R\) in \eqref{dual}. For each sampled \(s\) put \(b_{i,s}=(T_iT_k^{-1})^s\overline{f_i}\).
Encode the functions \(f_i,b_{i,s}\) at all points of the \(\Z^k\)-orbit of an original base point as a configuration in the compact metric product of \(2(k-1)\) closed unit disks over \(\Z^k\). The probability obtained by sampling \(s\) and then the base point is shift invariant, by measure preservation and commutation. Pass to a weakly convergent subsequence of these probabilities; denote the limit system by \(U_1,\ldots,U_k\), the coordinate shifts, with origin functions \(F_i,G_i\). This subsequence still gives the same weak limit \(R\), and the limiting system does not depend on \(u\). For \(k=1\) this encoding has no functions and is simply a one-point system.

Fix \(u<v\) and \(m\ge r\). For \(N\ge m\), write the lower sample as \(d+h\), with independent \(d\) of law \(\alpha=\rho_r^u*\cdots *\rho_{m-1}^u\) and \(h\) of law \(\sigma_{m,N,t}^u\). For \(M>N\) expand \(A_{r,N,t}^u(R_M)\). In the inner sum replace the upper sample by \(s+h\), at cost at most \(\eta_m(u,v)\) in \(L^\infty\), since every integrand is bounded by one and \eqref{absorb} controls its changed law. The outer factor from \(T_k^{d+h}R_M\) becomes \(T_k^{d-s}\phi_M\), and commutation gives
\[
 T_k^{d+h}(T_iT_k^{-1})^{s+h}
   =T_i^hT_k^d(T_iT_k^{-1})^s.
\]
Hence within this error the expanded average is
\begin{equation}\label{lower}
 \E_{d,s}(T_k^{d-s}\phi_M)
      \E_h\prod_{i<k} T_i^h[(T_i^d f_i)(T_k^d b_{i,s})].
\end{equation}
The crucial outer factor is independent of \(h\). For two endpoints \((N,t),(N',t')\), choose \(M>\max(N,N')\) along the fixed upper subsequence. Subtract \eqref{lower}, apply Jensen's inequality to the two outer averages and discard the bounded factor. Pass \(M\to\infty\) to get
\begin{align}\label{compare}
 &\|A_{r,N,t}^u(R)-A_{r,N',t'}^u(R)\|_2\\
 &\qquad\le 2\eta_m(u,v)
 +\left(\E_{d\sim\alpha}
       \|B_{m,N,t}^u(d)-B_{m,N',t'}^u(d)\|_2^2\right)^{1/2},\notag
\end{align}
where \(B\) is the corresponding order-\((k-1)\) average on the compact limit system of the fixed inputs
\((U_i^d F_i)(U_k^d G_i)\).
For rigor, the left-hand differences converge weakly by bounded linearity, and the norm is weakly lower semicontinuous. The right-hand quadratic forms before the limit are finite sums of integrals of continuous cylinder functions in the orbit system (both lower endpoint configurations and the finite law of \(d\) are fixed). They therefore converge by weak convergence of the orbit probabilities. We have not used the inductive hypothesis on a moving sequence of inputs.

The inductive hypothesis applies to the fixed limit system and, simultaneously by countable intersection, to all integer \(d\) and starting indices \(m\). For almost every \(u<v\) it makes the last term of \eqref{compare} tend to zero uniformly when \(N,N'\to\infty\) for each \(m\), since \(\alpha\) has finite support. Then \(\eta_m(u,v)\to0\). This proves the announced convergence on \(R\).

To pass from individual upper dual inputs to all relevant ones, let \(W_{>u}\) be the closed linear span of \(\bigcup_{v>u}\mathcal D_v\), and \(W_{\ge u}\) the analogous span for \(v\ge u\). For \(u<u'\) the latter space at \(u'\) is contained in \(W_{>u}\). Thus the differences \(W_{\ge u}\ominus W_{>u}\) are pairwise orthogonal and at most countably many are nonzero in the separable factor. For each rational \(w\) choose a countable subset of \(\bigcup_{v>w}\mathcal D_v\) generating \(W_{>w}\); this is possible by separability and density of the algebraic span. The preceding result on each selected element, after removing a countable union of null sets, gives convergence on \(W_{>w}\) at almost every \(u<w\), first by linearity and then closure in \(L^2\) using the contraction bound. Since \(W_{>u}=\overline{\bigcup_{w\in\mathbb Q,\ w>u}W_{>w}}\), convergence extends to \(W_{>u}\): the set of inputs for which the uniform \(L^2\) Cauchy criterion holds is a closed linear subspace, by contractivity of each \(A^u_{r,N,t}\). For all but countably many \(u\), this space \(W_{>u}\) equals \(W_{\ge u}\), so convergence holds there as well. On its orthogonal complement the first part of the proof gives convergence to zero. Orthogonal decomposition now proves uniform endpoint Cauchy convergence on the entire factor. Intersect over the countably many starting indices.

For fixed \(N,N',t,t'\), the norm of the difference of the two averages is measurable in \(u\), since the integer laws are pointwise measurable and the averages are countable sums of measurable coefficients times fixed vectors (pointwise finite). Taking maxima over the finite terminal sets and supremum over the countable pair \(N,N'\ge K\) preserves measurability. This uniform pairwise Cauchy error tends to zero for almost every parameter, and is bounded by twice the input norm bound. Dominated convergence therefore proves \(L^2\) Cauchy convergence of the mixtures. The same argument with Fubini first applies for a jointly measurable auxiliary path and then integrates that path. The exceptional sets depend on the system and inputs; the final mixed probability laws do not.
\end{proof}

\begin{corollary}\label{boxes}
Suppose in block \(i\) the integer law \(\gamma_i^u\) is the law of a sum of \(r_i\) fixed integer coefficients times independent uniform draws from \([1,H_i(u)]\). Let \(\rho_i^u\) add an independent \(P_i\) times a uniform integer from \([1,J_i(u)]\), and let \(C_i=\{P_i t:1\le t\le M_i\}\). If for each \(u<v\)
\[
 \sum_i\left(r_i\frac{H_i(u)}{H_i(v)}
       +\frac{J_i(u)+M_i}{J_i(v)}\right)<\infty ,
\]
the criterion \eqref{absorb} holds.
\end{corollary}
\begin{proof}
For any smaller tail sample, shift the corresponding independent coordinates in the larger law by their actual sampled values. A uniform interval of length \(H\) translated by \(b\) has \(\ell^1\) difference at most \(2|b|/H\), including when \(|b|\ge H\). Each old ordering coordinate shifts by at most \(J_i(u)\), and the last by at most \(M_i\); because \(M>N\), all such coordinates are interior to the upper law. Telescoping the product laws gives the sum of these bounds; linear integer pushforward does not increase \(\ell^1\) distance. The resulting bound is twice the tail of the displayed summable series, uniformly in the parameters of \eqref{absorb}. 
\end{proof}
For example, arbitrary integer coefficients in successive blocks with \(r_i=1\), \(P_i=0\), \(H_i(u)=J_i(u)=\lfloor e^{i(1+u)}\rfloor\), \(M_i=1\), meet this criterion. They need not have any invariance under a unit translation: if the coefficients are all even, their finite laws are supported on even integers. This illustrates why \eqref{absorb} uses two parameters rather than an assumed same-parameter Følner property.

\section{A universal equal-weight extraction}\label{sec:extraction}
We next turn a weighted finite sample into a set of distinct coordinates, preserving all power averages simultaneously.
\begin{lemma}\label{extract}
Fix \(k\ge2\), \(e=2^{-k-5}\), a large integer \(M\), \(K=\lceil M^{1+e}\rceil\), and \(L_0=M^{1-e}\). Suppose \(\pi\) is a probability on \(Y\times[1,K]\), \(Y\subset\Z\), with
\[
 |Y|\le M^e,\qquad\sum_y\pi(y,s)\le1/M\quad(1\le s\le K).
\]
There is a set \(B\) in the support of \(\pi\), with at most one point per second coordinate, and
\(|B|/L_0=1+O_k(M^{-e})\).
For every integer \(P,z\), every invertible probability-preserving system \(T\), and bounded complex \(|f_i|\le1\), replacing \(\pi\) by the uniform law on \(B\) changes
\[
 \E_{(y,s)}\int\prod_{j=0}^k T^{j(z+y+Ps)}f_j\,d\mu
\]
by at most \(O_k(M^{-e})\). Thus for arbitrary integer positions of span at most \(k\) after including zero, the \(L^2\) error in power averages is \(O_k(M^{-e/2})\).
\end{lemma}
\begin{proof}
Select independent Bernoulli variables \(X_{y,s}\) of means \(L_0\pi(y,s)\le M^{-e}\). Put \(D_y(s)=X_{y,s}-L_0\pi(y,s)\), extended by zero on the cyclic group \(G=\Z/q\Z\), \(q=(k+2)K\). For a function \(D\) on \(G\), define the normalized uniformity norm by
\[
 \|D\|_{U^l}^{2^l}=\E_{x,h_1,\ldots,h_l\in G}
      \prod_{\omega\in\{0,1\}^l}\mathcal C^{|\omega|}
         D(x+\omega\cdot h).
\]
Here \(\mathcal C\) is conjugation. For \(D_y\), when cube vertices are all distinct the expectation over the Bernoulli sample is zero by independence and centering. A given equality of two distinct cube vertices has probability \(1/q\), because the difference includes a coefficient \(1\) or \(-1\) in one independent coordinate. Since \(|D_y|\le1\), the expected cube norm to the \(2^{k+1}\)-th power is at most \(4^{k+1}/q\) by a union bound.

We show explicitly how this controls all the scalar averages without a union over systems. Fix one \(y\), absorb \(j(z+y)\) in the functions, and put \(U=T^P\). For a fixed underlying point form the bounded functions \(g_j\) of the orbit \(U^x\) for representatives \(0,\ldots,q-1\), cutting \(g_0\) to \(0\le x<K\). The normalized finite-group estimate is
\begin{equation}\label{gowers}
 |\E_{s,x\in G}D_y(s)\prod_{j=0}^k g_j(x+js)|
      \le\|D_y\|_{U^{k+1}}.
\end{equation}
For detail, at step \(j\) introduce the coordinate \(z_j=x+js\); \((x,s)\mapsto(z_j,s)\) is a bijection over every cyclic group. Given all previous difference variables, the remaining factors from any fixed class \(i\) are bounded functions of \(x+is\) and those variables, since the shifts from earlier steps were \((x,s)\mapsto(x-i'h,s+h)\). Fix \(z_j\) and the previous differences and apply Cauchy--Schwarz to discard the factors of class \(j\), of modulus at most one. Expanding the square then pairs two independent \(s\)-variables with difference \(h\); the second copy of \((x,s)\) is \((x-jh,s+h)\), keeping \(z_j\) unchanged. In both copies subsequently surviving factors of a class \(i\) depend only on \(x+is\) and the enlarged list of differences. The weight is differenced by \(D(s)\overline{D(s+h)}\), and after \(j+1\) steps contains the full alternating \(2^{j+1}\)-vertex cube in the independent \(h\)'s. Inductively, each squared upper bound is the average of that differenced weight times the remaining bounded classes, obtained by expansion of a nonnegative mean square; the next Cauchy--Schwarz squares it again. At step \(k\) all classes have been removed, leaving exactly \(\norm{D_y}_{U^{k+1}}^{2^{k+1}}\) bounding the original expectation to that power. Taking the root proves \eqref{gowers}. All changes of variables were the displayed shears \((x,s)\mapsto(z_j,s)=(x+js,s)\) with explicit inverse \((z_j,s)\mapsto(z_j-js,s)\), or their translations. They are bijections in every cyclic group; no inversion of a slope difference or primality assumption was used.

For nonzero weight \(1\le s\le K\) and \(0\le x<K\), all \(x+js\) are below \(q\), so no wraparound occurs. Integrate over the underlying probability space and use invariance under \(U^x\). The resulting signed original sum over \(s\) is multiplied by \(K/q^2\), hence after normalization by \(L_0\) the uniform scalar error is bounded by
\[
 \frac{q^2}{K L_0}\sum_y\|D_y\|_{U^{k+1}}.
\]
Its expectation is \(O_k(M^{3e-1/2^{k+1}})=O_k(M^{-e})\): Jensen applied to the cube estimate gives each norm \(O_k(q^{-1/2^{k+1}})\), and \(q^2/(K L_0)=O_k(M^{2e})\), \(|Y|\le M^e\). This also bounds the relative count error by taking constant inputs.

The expected number of unordered collisions of selected points with the same second coordinate is at most
\[
 \tfrac12 L_0^2\sum_s(\sum_y\pi(y,s))^2
             \le L_0^2/(2M).
\]
Select a realization for which the sum of the normalized collision count and the preceding uniform error is no larger than its expectation. For each occupied second coordinate retain just one point. The number deleted is bounded by the collision count, so its cost divided by \(L_0\) is \(O(M^{-e})\) both for all bounded scalar averages and for the cardinality. Renormalize by \(|B|=L_0(1+O_k(M^{-e}))>0\). For any scalar test \(G\) bounded by one, the change from \(L_0^{-1}\sum_BG\) to \(|B|^{-1}\sum_BG\) is at most \(||B|-L_0|/L_0=O_k(M^{-e})\). Combining it with the collision-removal and sampling bounds proves the claimed uniform error. Pairing product averages with a bounded test, using invariance to shift the positions and fill gaps, gives the \(L^1\) error by duality; as in Lemma~\ref{condition}, absolute value at most two gives the \(L^2\) assertion.
\end{proof}

\section{The convergence sequence}\label{sec:convproof}
Fix \(\epsilon=1/100\). Number the blocks \(N=2,3,\ldots\); the first output block will be \(3\). For each \(N\) take the consecutive-position table of Sections~\ref{sec:directions}--\ref{sec:ordered} with \(k=N\), prime \(p_N>400\), and \(d_N=2p_N-2\). Fix any full-support row probability once and for all. Let \(s_{N,i}\), \(1\le i\le r_N\), be independent directions from its marginal. Denote its constant in Lemma~\ref{condition} by \(\tau_N\), and choose finite positive \(r_N\) so large that
\begin{equation}\label{rchoice}
 p_N\tau_N^{r_N}\le2^{-2N-6}.
\end{equation}
Choose a positive integer \(D_N\ge N^2(1+\log(1+r_N))\). Use a single uniform parameter \(0<u<1\), and set
\[
 H_N(u)=\lfloor\exp((1+u)D_N)\rfloor.
\]
Conditional on \(u\), take the independent multipliers \(t_{N,i}\) uniformly in \([1,H_N(u)]\). The resulting effective block is \(h_N=(t_{N,i}s_{N,i})_i\) with circular label
\(\xi_N=p_N^{-1}\sum_i Q_N(t_{N,i}s_{N,i})\) modulo one. Each multiplier preserves the permitted line, so this label obeys the directional increment identity. Insert after each effective block one blank coordinate with integer position value \(P_N^{\rm ord}\), used to arrange the order of output points. Define the exponents \(e_N=2^{-N-5}\). At its terminal use the blank coordinate ranges from 1 to a positive integer \(M_N\), while in subsequent blocks it is drawn uniformly from
\[
 [1,J_N(u)],\qquad J_N(u)=\lfloor M_N^{1+e_{N+1}u}\rfloor .
\]
The label is zero on this coordinate. All draws are independent conditional on the shared \(u\).

We choose all \(M_N\) before assigning integer position values. The dependence order is: tables and \((p_N,d_N,\tau_N)\), then \(r_N,D_N,H_N\) and the finite bounds \(A_N\); then \(M_i,J_i\) in increasing \(i\), using \(B_{i+1}\) calculated from the already chosen earlier \(M_j\); finally the radices and position values \(P_j^{\rm ord}\), and only then the sample extraction. The exponents \(e_N\) are fixed in advance. Let \(A_j\) be a finite upper bound on the number of possible effective blocks \(h_j\), using the finite table and \(H_j(1)\). For \(N=i+1\) the number of possible offset values before inserting the two most recent ordering coordinates is at most
\[
 B_N=\prod_{j=2}^N A_j\prod_{j=2}^{N-2} J_j(1).
\]
This quantity depends only on the previous \(M_j\) with \(j<i\). Successively choose each \(M_i\) large enough that
\begin{gather*}
 B_{i+1}\le M_i^{e_{i+1}},\qquad e_{i+1}\log M_i\ge i^2,
 \qquad M_i^{-e_{i+1}}\le2^{-i},\\
 M_i> i^2\left(1+\sum_{3\le j<i} M_j M_{j-1}\right).
\end{gather*}
In addition take it so large that Lemma~\ref{extract} at \(k=i+1,M=M_i\) guarantees relative cardinality error below \(1/2\), \(L^2\) error below \(2^{-i}\), and cardinality at most \(M_i\). These requirements hold for all sufficiently large \(M_i\) for that fixed \(i\): the constants depend only on \(i+1\) and \(L_0/M_i=M_i^{-e_{i+1}}\to0\). This induction has no dependence on position sizes or an eventual chosen sample.

The \(j\)-th output block will have at most \(M_jM_{j-1}\) entries. The coordinate bounds are finite from \(H_j(1)\), the maximum direction multipliers and the two permitted ranges of the blank coordinate. Apply Lemma~\ref{embed} in its phase version, with blank ordering digits, retaining its no-carry estimate. In addition require \(P_{j-1}^{\rm ord}\) to exceed
\[
 4\max_{1\le l\le1+\sum_{3\le i\le j}M_iM_{i-1}}(1+F(l))
\]
for every \(j\ge3\). All these bounds are now fixed and can be imposed when choosing the radices, so they do not alter the earlier distribution choices. Denote the resulting integer images of effective blocks by \(\phi_j(h_j)\).

\subsection{The unconditioned convolution law}
For a terminal stage \(N\) and fixed \(1\le t\le M_N\), take the positive probability distribution of
\begin{equation}\label{n}
 n=\sum_{j=2}^N\phi_j(h_j)
       +\sum_{j=2}^{N-1}P_j^{\rm ord}z_j+P_N^{\rm ord}t,
 \qquad z_j\ \text{uniform on }[1,J_j(u)]
\end{equation}
conditional on \(u\), then mix \(u\) uniformly. Fix an entire infinite path of directions. The effective coordinates are then fixed integer coefficients multiplied by independent uniform initial intervals, and \eqref{n} is exactly the law of Corollary~\ref{boxes}. For each \(u<v\) the two summability requirements hold. For example the quotient \(H_j(u)/H_j(v)\le2e^{-(v-u)D_j}\) for all large \(j\); multiplication by \(r_j\) and the lower bound on \(D_j\) gives a summable tail (when \((v-u)j^2\ge2\), the factor depending on \(\log(1+r_j)\) is at most one). The other quotient satisfies
\[
 \frac{J_j(u)+M_j}{J_j(v)}
 \le4\exp(-(v-u)e_{j+1}\log M_j)
 \le4e^{-(v-u)j^2}
\]
for all large \(j\), using \(u>0\). Thus Theorem~\ref{conv} gives convergence of all fixed finite commuting averages in \(L^2\) for these mixed laws, uniformly over the current terminal choice. Joint measurability follows at each finite stage from the finite coordinate support and the measurable floors of continuous functions, so integrating over the independent direction paths is legitimate. In this argument no condition on labels has yet been applied.

\subsection{Condition the last block to set its phase}
Fix target phases \(\theta_N\in\R/\Z\), to be chosen alternating. Draw the shared \(u\), all earlier effective and ordering coordinates according to \eqref{n}, but not the last effective block. Given these outer data choose \(b\in\mathbb F_{p_N}\) so that
\[
 \left\|\sum_{j<N}\xi_j+b/p_N-\theta_N\right\|
                  \le\frac1{2p_N}
\]
using the nearest of the equally spaced \(p_N\) lattice points of the circle (ties resolved by smallest representative). This deterministic choice uses the effective prefix labels alone, not any of the ordering coordinates. Condition only the independent directions and multipliers of the final effective block on the event that its label equals \(b/p_N\). This event has probability at least \(1/(2p_N)\) by Lemma~\ref{condition} and \eqref{rchoice}. The outer law is unchanged. For any fixed finite tuple of integer powers which, together with zero, has span at most \(N\), the changed average differs in \(L^2\) from the unconditioned one by at most \(\sqrt{8p_N\tau_N^{r_N}}\), uniformly in \(t\). This tends to zero; in particular for any fixed tuple all sufficiently large \(N\) qualify. The laws of the conditioned times still converge to the same limit for every single transformation and tuple. Meanwhile every time in their support has phase label within \(1/(2p_N)\) of the prescribed phase.

\subsection{Select equally weighted distinct points}
Under the conditioned law \eqref{n}, express the time as \(P_N^{\rm ord}t+y+P_{N-1}^{\rm ord}s\), where \(s=z_{N-1}\). The joint distribution \(\pi\) of \(y,s\) does not depend on \(t\); neither the phase choice nor label conditioning uses the blank coordinates. The count of possible \(y\) is at most \(B_N\le M_{N-1}^{e_N}\). Conditional on \(u\), \(s\) is unchanged uniform on \([1,J_{N-1}(u)]\) and has each atom at most \(1/M_{N-1}\); mixing preserves that marginal bound. Its support is contained in \([1,\lceil M_{N-1}^{1+e_N}\rceil]\). Lemma~\ref{extract} with \(M=M_{N-1}\), \(k=N\) selects a set \(B_N'\) in the support with distinct second coordinates, whose size \(b_N'\) satisfies
\[
 \tfrac12 M_{N-1}^{1-e_N}\le b_N'\le M_{N-1},
 \qquad b_N'/M_{N-1}\to0.
\]
The last limit follows from the relative cardinality bound and \(M_{N-1}^{-e_N}\le2^{-(N-1)}\). The coordinate map is injective on permitted integer vectors by the highest-difference estimate; every offset in the law has permitted digits even if several draws yield the same effective vector. For each of \(1\le t\le M_N\) list the set of integers \(P_N^{\rm ord}t+y+P_{N-1}^{\rm ord}s\), \((y,s)\in B_N'\), in increasing order, concatenating groups in increasing \(t\) and then increasing \(N\ge3\). Within each group the highest differing coordinate is at least the preceding ordering digit, since that digit is distinct by construction; it may be an even later effective digit. Across groups the current ordering digit is the highest differing digit. For successive blocks the later one has a new positive highest blank coordinate. Thus every integer is positive, ordering is strict, and gaps and first value exceed the prescribed bounds imposed on position values. No weight is implemented by repeating an integer.

For each fixed single transformation and tuple of coefficients, every complete sufficiently late group of length \(b_N'\) has average uniformly close to the limiting average of the mixed laws: the unconditioned convergence, conditioning error \eqref{rchoice}, and extraction error \(2^{-(N-1)}\) have all been proved uniformly over the terminal ordering value. By convex averaging, all unions of completed groups converge to that common limit, since the finitely many initial groups have finite size. For an arbitrary prefix only the last group may be incomplete. On reaching block \(N\ge4\), at least \(M_{N-1}\) terms have already been listed in the previous block because \(b_{N-1}'\ge1\). The incomplete group contributes a fraction at most \(b_N'/M_{N-1}\to0\); boundedness of the input products gives the same vanishing error in \(L^2\). Hence every Cesàro prefix along the resulting sequence \(n_j\) has the first property in Theorem~\ref{th:convsep}.

\subsection{Divergence and one-event reduction}
For each selected time in output block \(N\), \eqref{phase} and the prescribed label approximation give
\[
 \left|\int g_0 S^n g_1 T^n g_2\,d\nu
              -e(\theta_N)\right|
       \le2\epsilon+\pi/p_N<1/20.
\]
Choose \(\theta_N=0\) for even \(N\) and \(1/2\) for odd \(N\). The length of block \(N\) is \(M_N b_N'\ge M_N\), whereas the sum of preceding block lengths is at most \(\sum_{3\le j<N} M_jM_{j-1}<M_N/N^2\). The scalar Cesàro averages at alternating block endpoints therefore stay in disjoint neighborhoods of \(1\) and \(-1\); the error from previous terms is at most \(2/N^2\). This proves divergence of the three-function scalar correlation averages.

There exist three events \(E_0,E_1,E_2\) whose scalar corner averages diverge. Otherwise expand three finite complex simple functions into their indicator components and use the assumed convergence for every triple of events. Approximate \(g_0,g_1,g_2\) uniformly by finite simple functions; the errors in their product integrals are uniformly bounded by the sum of three approximation errors times fixed norm bounds. This would make the divergent correlations uniformly approximable by convergent scalar sequences, impossible.

Add two independent uniform cyclic three-point coordinates \(i,j\in\{0,1,2\}\) to the shift system. Define \(\widetilde S\) to advance \(i\) by one and apply \(S\) to the underlying point exactly when \(i\) wraps from 2 to 0; define \(\widetilde T\) analogously for \(j,T\). These are commuting invertible measure-preserving maps, because their actions on different coordinates commute and \(S,T\) commute. Define one event \(E\) by its slices \(E_0,E_1,E_2\) respectively at \((0,0),(1,0),(0,1)\), empty elsewhere. For \(a=3n+1\), starting at \((1,0)\) makes the horizontal endpoint land at \((2,0)\), and starting at \((0,1)\) makes the vertical endpoint land at \((0,2)\); neither slice is in \(E\). Thus only \((0,0)\) can contribute. From that slice the \(3n\) steps wrap \(n\) times and the last step goes from zero to one without wrap. The horizontal and vertical endpoints are respectively \((S^nx,1,0)\) and \((T^nx,0,1)\). Thus
\[
 \widetilde\nu(E\cap\widetilde S^{-a}E\cap\widetilde T^{-a}E)
       =\frac19\nu(E_0\cap S^{-n}E_1\cap T^{-n}E_2).
\]
Its Cesàro average diverges along \(a_j=3n_j+1\). The constructed space is standard, as a compact metrizable shift space with a finite extension. Its joint ergodic decomposition supplies a jointly ergodic component with divergence: if the scalar averages converged almost everywhere on components, bounded convergence would give convergence in the original system. A component on which they diverge necessarily has positive measure for \(E\), since otherwise all its corner measures vanish. Finally \(a_1>F(1)\) and the prescribed gaps persist under multiplication by 3 and addition of 1. For single-transformation power averages,
\(T^{c_i(3n_j+1)} f_i=T^{3c_i n_j}(T^{c_i}f_i)\); all such products converge by the already established property with integer positions \(3c_i\). This completes the proof of Theorem~\ref{th:convsep}.

\section{Relations between the two separations}
The recurrence sequence uses isolated symmetric finite blocks of directions carrying a nonzero label, and does not need the unconditioned block laws to converge. Its uniform lower bound applies to an individual step within each sufficiently late block, with the same block working for each given system after choosing the relevant step; it does not give a lower bound on the average over that block. The convergence sequence instead uses all earlier digit blocks as randomly drawn prefixes and a prescribed terminal label chosen after the earlier labels. The convergence of those unconditioned prefixes follows from Section~\ref{sec:parameter}, while the conditioning estimate is applied before averaging over the outer data and the equal-weight selection works for all power systems simultaneously. That order of quantifiers is why the resulting deterministic sequence is universal without choosing a single null set of parameters for uncountably many systems. The phase alternation then changes the commuting correlation directly; no divergence is inferred from the absence of recurrence. The final residue-class modification used to identify the three events with one event leaves convergence invariant but destroys recurrence.

Both separations admit the same arbitrary input sequence of gap lower bounds, while their actual sequences and witnesses generally differ. The algebraic and probabilistic constructions yield neither optimal density among all corner-free examples nor pointwise convergence statements.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, checking finite arithmetic cancellation identities, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.
\par\noindent\textit{Lean 4 formalization.} The numbered results are formalized in Lean 4; the source and verification information are available at \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/18b6c90ade154af993ef06e9b72a343dfdb9a23e/separating-recurrence-and-convergence-for-powers-and-commuting-transformations}{the fixed paper-specific repository commit.}

\end{document}